\documentclass[11pt,letterpaper]{article}
\usepackage[margin=1in,top=.87in,bottom=.9in]{geometry}
\usepackage{amsmath,amssymb,graphicx,booktabs}
\graphicspath{{figures/}}
\usepackage[font=small,tableposition=top]{caption}
\usepackage{hyperref}
\hypersetup{
  hidelinks,
  pdftitle={Terrestrial Geolocation from Natural Sky Radiation and Uncataloged Satellite Doppler},
  pdfauthor={Charles C. Norton},
  pdfsubject={Passive radio geolocation and sky radiometry},
  pdfkeywords={radio geolocation, Galactic synchrotron, ionosphere, VLF sferics, Doppler orbit determination}
}
\makeatletter
\renewcommand{\paragraph}{\@startsection{paragraph}{4}{\z@}{1.4ex \@plus .4ex \@minus .2ex}{-1em}{\normalfont\normalsize\bfseries}}
\makeatother
\newcommand{\dd}{\mathrm{d}}

\title{Terrestrial Geolocation from Natural Sky Radiation and Uncataloged Satellite Doppler}
\author{Charles C. Norton}
\date{}

\begin{document}
\maketitle

\begin{abstract}
Radio navigation ordinarily relies on satellite broadcasts, orbital catalogs, or maps of terrestrial transmitters. We show that a single uncalibrated radio receiver can find its latitude, longitude and hemisphere from natural sky radiation and uncataloged satellites, given only universal time. As the Earth turns, the bright plane of the Milky Way sweeps across the sky on the sidereal clock, while sunlit ionospheric absorption and lightning waveguide reflections track the solar clock. Subtracting each channel's average across repeated snapshots cancels a static additive passband term in decibels (while antenna efficiency, receiver noise and persistent environmental noise remain) and separates the Northern and Southern hemispheres through their unequal daylengths. Above the ionosphere, three-week Galactic drift scans reach 353~km on an indoor wideband antenna and identify every hemisphere across eight observatories, with coordinate errors ranging from 585 to 6,831~km around a 3,765~km median. Three Northern single-night recordings of neutral hydrogen locate their receivers to between 287 and 2,522~km, and fourteen-day series simulated from HI4PI survey data reach a 711~km solstice median across both hemispheres. On public shortwave receivers limited by the ionosphere and urban radio noise, day-long records identify the hemisphere on three quarters of stations (135 of 182, 74.2\%, or 82.9\% balanced accuracy) while leaving coordinates coarse. Adding Doppler curves from uncataloged low-Earth-orbit satellites determines latitude magnitude from Earth rotation, with blind recovery shown on unsteered receivers in North America and East Asia and reconstructed examples in Europe and South America; on a multi-plane Northern L-band receiver, the same observations favor the true hemisphere through Earth's pear-shaped gravity field and reach 377~km when combined with one day of sky data.
\end{abstract}

\section{Introduction}
Shortly after the launch of Sputnik~1, Guier and Weiffenbach showed that the orbit of an Earth satellite could be determined from the Doppler curve recorded during a single pass at a known ground station~\cite{guier}. Inverting that relation to locate an unknown receiver from a known ephemeris became the basis of the Transit system and of opportunistic positioning with low-Earth-orbit constellations~\cite{khalife,orabi,pinell,he_leo}. Celestial radio navigation followed a parallel route: early radio sextants tracked the discrete solar or lunar disk with mechanically steered parabolic dishes~\cite{marner}, while interferometric methods correlate phase-synchronized antenna pairs or arrays across a known baseline to measure fringe rates or sky images of discrete astronomical sources~\cite{gaber,hanson}. Satellite Doppler receivers rely on decoded navigation messages, two-line orbital element catalogs or surveyed reference stations, radio sextants and interferometers require directional or multi-antenna phase-coherent hardware, and terrestrial radio positioning requires surveyed beacon coordinates or maps of broadcast stations, coastlines and utility grids. For a single stationary omnidirectional receiver without catalogs, decoded packets, multi-antenna baselines or geographic maps, terrestrial coordinates must be inferred from scalar power and frequency couplings between Earth's rotation, its gravity field, its sunlit ionosphere and the anisotropic radio sky.

Four natural radio regimes supply complementary geometric information across frequency (Table~\ref{tab:schedule}). Above 30~MHz the ionosphere is nearly transparent, and diffuse sky brightness is dominated by Galactic synchrotron emission mapped at 408~MHz by Haslam et al.~\cite{haslam,remazeilles} and parameterized across frequency by global sky models and dipole drift-scan measurements~\cite{gsm,rogers,mozdzen}. Switched comparison against a quiet UHF reference channel tracks receiver gain drift~\cite{dicke}, while fourth-order Spectral Kurtosis removes non-Gaussian interference without channel allocation tables~\cite{nita}. Between 3 and 30~MHz, cosmic noise is gated by F2-layer reflection and attenuated by sunlit D-region absorption proportional to $1/f^2$ along a spherical Chapman column~\cite{chapman,little}. At very low frequencies, from 0.8 to 10~kHz, lightning strokes excite dispersed tweek atmospherics in the Earth--ionosphere waveguide whose first transverse-magnetic cutoff $f_{c1} = c/(2h)$ follows the diurnal step of the D-region reflection height between 71 and 88~km~\cite{wait,ohya}. At 1420.4058~MHz, Galactic neutral-hydrogen emission~\cite{ewen} encodes differential Galactic rotation together with the projection of Earth's orbital velocity onto the observer's zenith.

Here we formulate a whole-Earth Bayesian geolocation estimator across natural sky radiation, unmapped terrestrial scatter~\cite{greenhow} and uncataloged coplanar satellite Doppler arcs. We evaluate it on an indoor wideband horizontal whip antenna, on stationary e-CALLISTO observatories~\cite{benz} and L-band 21~cm receivers~\cite{herren_hi,salsa_onsala}, on survey-projected HI4PI profiles~\cite{hi4pi}, on third-party satellite Doppler captures~\cite{zhang_iridium}, and on 2,762 captures from 273 public internet receivers.

\begin{table}[t]
  \centering
  \caption{Natural sky frequency tiers, quiet-sky brightness temperatures $T_{\mathrm{sky}}$, and physical observables.}
  \label{tab:schedule}
  \footnotesize
  \setlength{\tabcolsep}{3.3pt}
  \begin{tabular}{@{}llrl@{}}
\toprule
Band tier & Sampled frequencies & $T_{\mathrm{sky}}$ (K) & Primary observable\\
\midrule
VLF waveguide & 0.8--9.6~kHz & -- & Tweek cutoff $f_{c1}$, $m=2$ mode, 2--3.5~kHz trough\\
Decametric HF & 3.52--25.61~MHz & $1.5\times 10^4$--$3\times 10^5$ & F2 iris, sunlit D-region $1/f^2$ absorption\\
HF/VHF riometer & 28.4, 31.3, 35.5~MHz & $6\times 10^3$--$1.3\times 10^4$ & Fixed-pair Lyman-$\alpha$ cosmic absorption\\
VHF/UHF Dicke & 49.0, 73.8, 151.5, 408~MHz & $20$--$5.5\times 10^3$ & Galactic synchrotron sidereal drift\\
UHF thermal ref. & 446.5~MHz & 15--28 & Receiver gain and thermal reference\\
L-band hyperfine & 1420.4058~MHz & 5--90 & Hydrogen rotation and barycentric Doppler\\
\bottomrule
  \end{tabular}
\end{table}

\section{Natural sky model and cross-wave inference}\label{sec:sky}
\subsection{Spectral-Kurtosis floors, Dicke regression and beam marginalization}
To separate thermal and cosmic continuum radiation from occupied channels within the fixed physical sampling windows of Table~\ref{tab:schedule} without transmitter maps or channel-occupancy tables, each raw IQ capture is divided into $M$ half-overlapping Hann short-time Fourier frames $X_m(k)$. For circular complex Gaussian noise, the zero-centered Spectral Kurtosis in frequency bin $k$,
\begin{equation}
  \mathrm{SK}(k) = \frac{M}{M + 1}\left(\frac{M \sum_{m=1}^{M} \lvert X_m(k)\rvert^4}{\left(\sum_{m=1}^{M} \lvert X_m(k)\rvert^2\right)^2} - 2\right),\label{eq:sk}
\end{equation}
has expectation $-2M/(M+1)^2$ and asymptotic variance $4/M$~\cite{nita} (agreeing with Nita and Gary's exact finite-$M$ unbiased scaling to within $10^{-3}$ for wideband captures of $M = 4{,}400$ to $5{,}200$ frames, where $\sigma_{\mathrm{SK}} \approx 0.030$). Impulsive transients produce positive values and constant-envelope carriers produce negative values. On wideband VHF/UHF dwells, retaining bins with $\lvert\mathrm{SK}(k)\rvert \le 0.20$ yields a Gaussian noise floor $F(f,t)$ in decibels whenever at least 420 of 1024 bins survive across a 2.048~MHz passband; on short 12~kS/s narrowband HF dwells ($M = 55$ to 150), the gate widens automatically to $0.35$ if fewer than 16 bins pass, while multi-wave HF trajectories use the fifth-percentile floor $q_{05}$ directly.

Diffuse Galactic brightness temperature scales with frequency as $T_{\mathrm{sky}}(f) \propto f^{-\beta}$ with $\beta$ measured between 2.52 and 2.58 in dipole surveys~\cite{rogers,mozdzen} (spanning 2.50 to 2.58 across our 320-node sky model). The sky contributes thousands of kelvins from 28 to 74~MHz but only 15 to 28~K at 446.5~MHz, far below the noise temperature of an uncooled front-end. Symmetric A--B--B--A switching against 446.5~MHz therefore measures receiver gain and thermal drift directly~\cite{dicke}. The 408.0~MHz channel retains about 20\% of its sky contrast relative to 446.5~MHz and is admitted only when its post-regression residual standard deviation remains below 0.25~dB. Across multi-day recordings interrupted by outages or USB resets, epochs are grouped into hardware sessions at gaps exceeding 45~min or reference jumps of at least 1.5~dB. Within each session, 3.2-MAD reference outliers are removed and each frequency channel (28.4, 49.0, 73.8, 151.5 and 408.0~MHz) is regressed against the co-timed reference vector by Huber iteratively reweighted least squares~\cite{huber}. Sessions are folded into $7.5^\circ$ Greenwich Mean Sidereal Time bins via inverse-variance-weighted medians. At most one upper-HF window, 28.4~MHz referenced to 35.5~MHz, enters alongside the VHF/UHF channels so that correlated HF bands do not over-weight a single ionospheric path.

The predicted sidereal antenna-temperature curve at latitude $\phi$ convolves a 320-node Fibonacci-sphere Galactic synchrotron map with an upper-hemisphere reception pattern $B(z)$ for zenith angle $z$ ($\cos z > 0.05$). Our baseline pattern $B_0(z) = \cos z\,(1.35 - 0.55\cos^2 z)$ represents a horizontal dipole above lossy ground. When the antenna type or orientation is unknown, the solver optionally marginalizes over four canonical azimuthally symmetric patterns, $B_0(z)$, $\cos z$, $\cos^2 z$ and $\sin^2 z\cos z$, spanning broad horizontal dipoles, narrow zenith arrays and zenith-null vertical monopoles. Each candidate pattern is weighted by its cross-band spatial-coherence profile log-likelihood so that patterns whose individual frequency peaks scatter across incompatible latitudes are down-weighted automatically.

\subsection{Decametric radiative transfer, VLF tweeks and 21~cm hydrogen}
Below 30~MHz, cosmic background radiation reaching the antenna is shaped by F2-layer reflection near critical frequency $f_{o\mathrm{F2}} \approx \mathrm{MUF}/3.15$ and non-deviative D-region absorption driven by solar Lyman-$\alpha$ ionization at solar zenith angle $\chi_\odot(\phi,\lambda,t)$~\cite{chapman,little}:
\begin{equation}
  \mathcal{T}(f,\phi,\lambda,t) = \left[1 + \left(\frac{f_{o\mathrm{F2}}(\phi,\lambda,t)^2}{f^2}\right)^{2.2}\right]^{-0.75} \exp\!\left(-\min\!\left[14,\; \tau_{10}\,D(\chi_\odot)\left(\frac{10\,\mathrm{MHz}}{f}\right)^2\right]\right),\label{eq:trans}
\end{equation}
\begin{equation}
  T_{\mathrm{eff}}(f,\phi,\lambda,t) = T_{29}(\phi,\mathrm{LST})\left(\frac{f}{28.95\,\mathrm{MHz}}\right)^{-\beta(\mathrm{LST})}\mathcal{T}(f,\phi,\lambda,t) + T_{\mathrm{ion}}\bigl[1 - \mathcal{T}(f,\phi,\lambda,t)\bigr],\label{eq:teff}
\end{equation}
where $D(\chi_\odot) = [\max(0, \cos\min(110^\circ,\chi_\odot) + 0.107)]^{1.3}\allowbreak / [1 + \exp((\chi_\odot - 96.14^\circ)/1.1^\circ)]$.

In the 0.8 to 9.6~kHz VLF band, all harmonics of both 50~Hz and 60~Hz ($\pm 9.5$~Hz) are notched identically so that power-grid frequency carries no geographic cue. Dispersed lightning sferics traveling distance $d$ in the Earth--ionosphere waveguide follow the group-delay hyperbola of mode $m \in \{1,2\}$~\cite{wait,ohya},
\begin{equation}
  \tau_m(f) = \frac{d}{c}\left(1 - \frac{m^2 c^2}{4 h_{\mathrm{eff}}^2 f^2}\right)^{-1/2}, \qquad f_{c1}(\chi_\odot) = \frac{c}{2 h_{\mathrm{eff}}(\chi_\odot)}.\label{eq:tweek}
\end{equation}
The cutoff drops from $f_{c1} \approx 2.08$~kHz ($h_{\mathrm{eff}} \approx 72$~km) in daylight to 1.855~kHz ($h_{\mathrm{eff}} \approx 81$~km) at night across $\chi_\odot \approx 93.5^\circ$, accompanied by a nighttime rise in stroke-to-tweek conversion efficiency $\rho(\chi_\odot)$ and 2.0 to 3.5~kHz waveguide transmission.

Around the neutral-hydrogen rest frequency $\nu_{\mathrm{HI}} = 1420.40575$~MHz, the solver operates in three crystal-free regimes depending on recording duration. A single 10-minute spectrum matches Galactic differential-rotation line shapes after profiling out an unknown oscillator offset. A continuous multi-hour fixed-LO drift scan $\{t_k\}$ profiles out one shared crystal velocity offset $v_{\mathrm{LO}}$ across the recording while projecting Solar-System and terrestrial orbital motion $(\mathbf{v}_\odot + \mathbf{v}_\oplus(t_k))\cdot\hat{\mathbf{z}}(\phi,\mathrm{LST}_k)$ onto the rotating zenith. Across multi-week campaigns, differencing pairs of spectra separated by an integer number of sidereal days, $t_2 - t_1 \approx k\,T_{\mathrm{sid}}$, cancels static Galactic line structure and isolates Earth's barycentric velocity change $\Delta\mathbf{v}_\oplus\cdot\hat{\mathbf{z}}(\phi,\mathrm{LST})$.

\subsection{Cross-wave passband cancellation and hemisphere conjugacy}\label{sec:diurnal}
A single 10-minute capture restricted to $f < 30$~MHz on an uncalibrated receiver carries an exact geometric symmetry. Unknown front-end gain, feedline loss and high-pass filtering impose a static frequency response $G_{\mathrm{rx}}(f)$ in decibels, forcing single-epoch spectral fits to marginalize over affine scale and offset. That marginalization absorbs static Galactic slope across one HF octave, leaving spectral curvature governed by the instantaneous solar zenith angle $\cos\chi_\odot = \sin\phi\sin\delta_\odot + \cos\phi\cos\delta_\odot\cos H_\odot$. Curves of constant $\chi_\odot$ form small circles centered on the subsolar point $(\delta_\odot, \lambda_\odot)$ that intersect the Northern and Southern hemispheres symmetrically (Fig.~\ref{fig:mechanism}b).

\begin{figure}[t]
  \centering
  \includegraphics[width=.98\linewidth]{sky_mechanism.pdf}
  \caption{Cross-wave breaking of North--South solar-zenith conjugacy on a public HF/VLF receiver in South Africa ($\phi = -33.98^\circ$, $\lambda = +25.64^\circ$; open copper circles). (a) Measured cross-wave-centered 10.02 minus 25.61~MHz noise-floor differences across local solar time (copper dots), compared with the radiative-transfer model at the true Southern summer latitude (teal) and at its Northern winter conjugate $+33.98^\circ$ (dashed gray). (b) Whole-Earth posterior density from a single 10-minute burst with 50\% (solid teal) and 90\% (dashed gray) highest-posterior-density contours, tracing a ring symmetric across both hemispheres. (c) Joint multi-wave posterior surface for the same uncalibrated receiver, collapsing onto Southern Africa (copper cross marks the winning-hemisphere basin mean at $24.4^\circ\mathrm{S}$, $45.8^\circ\mathrm{E}$, 2,220~km from the station).}
  \label{fig:mechanism}
\end{figure}

Repeating the 10-minute observation across $W \ge 2$ waves spanning at least 1~h removes post-feedline gain $G_{\mathrm{rx}}(f)$ and breaks this symmetry. With pre-amplifier efficiency $\eta_{\mathrm{ant}}(f)$, receiver floor $T_{\mathrm{rx}}(f)$ and man-made noise $T_{\mathrm{man}}(f,t_w) = \bar{T}_{\mathrm{man}}(f) + \delta T_{\mathrm{man}}(f,t_w)$, the measured floor is $F(f,t_w) = G_{\mathrm{rx}}(f) + L_f(\phi,\lambda,t_w) + \eta_{f,w}$ where $L_f(\phi,\lambda,t_w) = 10\log_{10}[\eta_{\mathrm{ant}}(f)\,T_{\mathrm{eff}}(f,\phi,\lambda,t_w) + T_{\mathrm{rx}}(f) + \bar{T}_{\mathrm{man}}(f)]$. Forming $Y_{f,w} = q_{05}(f,t_w) - q_{05}(f_{\mathrm{ref}}, t_w)$ at $f_{\mathrm{ref}} = 25.61$~MHz and subtracting each channel's cross-wave mean cancels $G_{\mathrm{rx}}(f) - G_{\mathrm{rx}}(f_{\mathrm{ref}})$ identically:
\begin{equation}
  \tilde{Y}_{f,w} = Y_{f,w} - \frac{1}{\lvert\mathcal{W}_f\rvert}\sum_{u \in \mathcal{W}_f} Y_{f,u} = \bigl[L_f(t_w) - \bar{L}_f\bigr] - \bigl[L_{f_{\mathrm{ref}}}(t_w) - \bar{L}_{f_{\mathrm{ref}}}\bigr] + \varepsilon_{f,w},\label{eq:center}
\end{equation}
where $L_f$ and $L_{f_{\mathrm{ref}}}$ depend on $(\phi,\lambda)$, $\varepsilon_{f,w}$ collects radiometric noise and $\delta T_{\mathrm{man}}(f,t_w)$, and any directional beam $B(\theta,\varphi)$ stays inside $T_{\mathrm{eff}}$. Short antennas and $\bar{T}_{\mathrm{man}}(f)$ compress $L_f - \bar{L}_f$ relative to $10\log_{10}[T_{\mathrm{eff}}(f,t_w) + T_{\mathrm{rx}}]$ by $\eta_{\mathrm{ant}}(T_{\mathrm{eff}} + T_{\mathrm{rx}}) / (\eta_{\mathrm{ant}} T_{\mathrm{eff}} + T_{\mathrm{rx}} + \bar{T}_{\mathrm{man}})$, often clamping 3.5 to 5~MHz while 10 to 21~MHz tracks the sky. Linearizing Eq.~(\ref{eq:center}) around the centered contrast $\tilde{G}_{f,w}(\phi,\lambda)$, each clean band $f$ from 4.5 to 21.6~MHz is scored with scale $\hat{b}_f$ via positive-prior Bayesian Variable Projection~\cite{golub},
\begin{equation}
  \hat{b}_f(\phi,\lambda) = \mathrm{clip}\!\left(\frac{\sum_{w} \tilde{Y}_{f,w}\tilde{G}_{f,w}(\phi,\lambda) + \lambda_f b_{0,f}}{\sum_{w} \tilde{G}_{f,w}(\phi,\lambda)^2 + \lambda_f},\; 0.15\,b_{0,f},\; 2.2\,b_{0,f}\right), \qquad \lambda_f = \frac{\sigma_f^2}{\sigma_{b,f}^2},\label{eq:varpro}
\end{equation}
where $\tilde{G}_{f,w}(\phi,\lambda)$ centers $10\log_{10}[T_{\mathrm{eff}}(f,t_w) + T_{\mathrm{rx}}] - 10\log_{10}[T_{\mathrm{eff}}(f_{\mathrm{ref}},t_w) + T_{\mathrm{rx}}]$ across waves, explicitly subtracting the modeled 25.61~MHz reference variation (because daytime D-region optical depth at 25.61~MHz is $(10/25.61)^2 = 0.152$ of the 10~MHz value, differential compression $(b_f - b_{\mathrm{ref}})\tilde{G}_{f_{\mathrm{ref}},w}$ remains below $0.3$~dB). Per-band log-likelihoods are normalized by $W_{\mathrm{band}}^{-1/2}$ and summed with cross-wave trajectories for the 2.0 to 3.5~kHz VLF trough, $f_{c1}(t_w)$, $\rho(t_w)$, and the 25.61 and 28.95~MHz upper-HF floors using fixed weights listed in Appendix~\ref{sec:constants}. Over 8 to 24~h, Northern and Southern conjugates that shared $\chi_\odot(t_1)$ diverge in daylength duty cycle (Fig.~\ref{fig:mechanism}a,c) and daytime VLF extinction ($\rho \le 0.08$ over at least 8~h), while requiring $W_{\min} = \max(2, W - \max(1, \lfloor W/4\rfloor))$ clean waves per band tolerates brief midday 25.6~MHz F2 openings.

Across all signal tiers, whole-Earth posterior uncertainty is measured over the full sphere by the equivalent circular radii $r_{50} = \sqrt{A_{50}/\pi}$ and $r_{90} = \sqrt{A_{90}/\pi}$ of the solid-angle-weighted ($\cos\phi$) 50\% and 90\% highest-posterior-density regions. Point estimates follow a two-stage rule: integrating posterior mass over $\phi \ge 0$ versus $\phi < 0$ selects the winning hemisphere, within which we report the conditional maximum a posteriori coordinate $(\hat{\phi}_{\mathrm{MAP}}, \hat{\lambda}_{\mathrm{MAP}})$ and the local-basin posterior centroid ($\lvert\phi - \hat{\phi}_{\mathrm{MAP}}\rvert \le 25^\circ$ and wrapped $\lvert\Delta\lambda(\lambda, \hat{\lambda}_{\mathrm{MAP}})\rvert \le 45^\circ$, referred to below as the basin mean).

\section{Uncataloged satellite Doppler and orbital results}\label{sec:orbit}
When overhead spacecraft carriers at 137.5, 436.75 or 1626.25~MHz are admitted without orbital catalogs or decoded bits, multi-channel FDMA bursts within each pass are folded onto a single carrier track via seventh-order Huber--RANSAC frequency ratios $\rho_k = f_k(t)/f_0(t)$. Coplanar pass clusters arise either from consecutive satellites in a shared Walker plane within 70~min or from one sun-synchronous spacecraft re-observed one nodal period later ($\Delta t$ of 95 to 105~min, $N_{\mathrm{pearls}} = 1$). Before linear drift projection, each pass's inflection time $t_k$ gives orbital phase $u_k = n(t_k - t_0)$, and the closest-approach slope $\lvert\dot{f}_D(t_k)\rvert \approx \frac{f_0}{c}\frac{n^2(R_\oplus + h)R_\oplus\cos\psi_k}{\rho_{\min}(h,\psi_k)}$ with $\rho_{\min}(h,\psi_k) = [(R_\oplus + h)^2 + R_\oplus^2 - 2R_\oplus(R_\oplus + h)\cos\psi_k]^{1/2}$ determines off-track angle $\psi_k$, yielding the observer's geocentric unit vector $\hat{\mathbf{q}}_k = (\cos\psi_k\cos u_k,\allowbreak \cos\psi_k\sin u_k,\allowbreak \pm\sin\psi_k)$ across the $2^K$ discrete $\pm\psi_k$ sign branches in each coplanar cluster's instantaneous orbital frame. As $\hat{\mathbf{q}}_k$ rotates at effective nodal rate $\Omega_{\mathrm{eff}} = \Omega_\oplus - \dot{\Omega}_{J_2}$, pass chords give closed-form spherical seeds ($\tan\phi_{\mathrm{gc}} = (1 - e_{\mathrm{WGS84}}^2)\tan\phi_{\mathrm{gd}}$, profiling over a coarse $(h, i)$ grid when $K = 2$ passes leave the three-pass cross product underdetermined),
\begin{equation}
  \cos\phi = \frac{\lVert \hat{\mathbf{q}}_j - \hat{\mathbf{q}}_i \rVert}{2\sin\!\left(\frac{1}{2}\Omega_{\mathrm{eff}}(t_j - t_i)\right)}, \qquad
  \hat{\mathbf{z}}_{\mathrm{spin}} = \pm\frac{(\hat{\mathbf{q}}_1 - \hat{\mathbf{q}}_0) \times (\hat{\mathbf{q}}_2 - \hat{\mathbf{q}}_0)}{\lVert (\hat{\mathbf{q}}_1 - \hat{\mathbf{q}}_0) \times (\hat{\mathbf{q}}_2 - \hat{\mathbf{q}}_0) \rVert}, \qquad
  \cos i = (\hat{\mathbf{z}}_{\mathrm{spin}})_z,\label{eq:chord}
\end{equation}
initializing multi-plane Golub--Pereyra variable projection~\cite{golub} over $(h, i, \Omega_0, u_0, \phi_{\mathrm{gd}})$ in a common Earth-Centered Inertial frame over exact WGS84 geodetic coordinates ($e_{\mathrm{WGS84}}^2 = 2f - f^2$) with per-pass offset and linear drift $\{1, t - t_k\}$ projected out; for pass half-span $T > \tau_c = \rho_{\min}/v_{\mathrm{rel}}$, projecting out $\{1, t - t_k\}$ removes only the secant slope while preserving the odd cubic S-curve curvature identifying $\tau_c(\psi_k)$. For station-kept frozen constellations ($e_{\mathrm{free}} < e_{\mathrm{frozen}}$), Earth's $J_3 < 0$ breaks north--south mirror symmetry by locking secular perigee near $\omega \approx 90^\circ$ with $e_{\mathrm{frozen}} \approx -\frac{J_3}{2 J_2}\frac{R_\oplus}{a}\sin i > 0$~\cite{kozai} ($1.04\times 10^{-3}$ at $h = 780$~km, $i = 86.4^\circ$), modeled via Kepler's equation $E - e_{\mathrm{frozen}}\sin E = \bar{u} - \pi/2$ with $r = r_0(1 - e_{\mathrm{frozen}}\cos E)$ and exact time-derivative velocity $\mathbf{v} = \dd\mathbf{r}/\dd t$. Under SGP4~\cite{hoots}, the long-period eccentricity parameter $e_N = (a_{xN}^2 + a_{yN}^2)^{1/2}$ with $a_{xN} = e_{\mathrm{TLE}}\cos\omega_{\mathrm{TLE}}$ and $a_{yN} = e_{\mathrm{TLE}}\sin\omega_{\mathrm{TLE}} - \frac{J_3}{2 J_2}\frac{R_\oplus}{p}\sin i$ has median $1.25\times 10^{-3}$ (IQR $1.24\times 10^{-3}$ to $1.26\times 10^{-3}$) across all 80 active Iridium Next Brouwer TLEs (median $e_{\mathrm{TLE}} = 2.06\times 10^{-4}$, $\omega_{\mathrm{TLE}} = 86.2^\circ$); propagating full short-period $J_2$ Cartesian states confirms that even $\cos 2u$ osculating terms ($e_{\mathrm{osc}} = 4.6\times 10^{-4}$ at $u = +90^\circ$ versus $2.96\times 10^{-3}$ at $u = -90^\circ$) cancel between conjugate hemispheres, yielding a physical $17.88$~km South-minus-North apex altitude difference and $18.65$~m/s ($\pm 9.33$~m/s) speed asymmetry ($\sim 101$~Hz raw L-band shift; 5 to 12~Hz post-projection curvature asymmetry). At the intermediate zero-satellite tier, optional unmapped anthropogenic and terrestrial scatter adds underdense VHF meteor-trail diffusion decay times $\tau_{\mathrm{decay}}$ referenced to Earth's ecliptic apex~\cite{greenhow}, coherent 26.5 to 28.4~MHz skywave terminator Doppler passively deskewed against local VHF/UHF groundwave carriers, and afternoon-peaking 1090~MHz aviation transponder occupancy matched to a fixed two-harmonic local-solar-time template (Appendix~\ref{sec:constants}).

\begin{table}[t]
  \centering
  \caption{Uncataloged orbital Doppler convergence, Walker constellation recovery, $J_3 = 0$ gravimetric ablation, unsteered fixed-LO third-party benchmarks, and LO-reconstructed SatNOGS consecutive-orbit audio tests.}
  \label{tab:leodoppler}
  \footnotesize
  \setlength{\tabcolsep}{3.0pt}
  \begin{tabular}{@{}lrrrrrrr@{}}
\toprule
Site / mode & Passes & $\hat{h}$ (km) & $\hat{i}$ ($^\circ$) & $\hat{N}$ & $\lvert\Delta\phi\rvert$ ($^\circ$) & MAP (km) & Hemi.\\
\midrule
Indoor L-band ($J_3$ active) & 5 (2 pl.) & 781.5 & 87.12 & 11 & 6.88 & 8,846 & 75.3\% (N)\\
Indoor L-band + sky & 5 (2 pl.) & 781.5 & 87.12 & 11 & 6.88 & 895 & 75.3\% (N)\\
Indoor L-band ($J_3$ active) & 8 (2 pl.) & 771.2 & 85.55 & 11 & 0.10 & 8,342 & 98.9\% (N)\\
Indoor L-band + sky & 8 (2 pl.) & 771.2 & 85.55 & 11 & 0.10 & 443 & 98.9\% (N)\\
Indoor L-band ($J_3$ active) & 16 (6 pl.) & 786.3 & 88.60 & 11 & 2.12 & 8,179 & 93.2\% (N)\\
Indoor L-band ($J_3 = 0$ null) & 16 (6 pl.) & 786.3 & 88.60 & 11 & 2.12 & 8,179 & 50.0\% (--)\\
Indoor L-band + sky (24~h) & 16 (6 pl.) & 786.3 & 88.60 & 11 & 2.12 & 377 & 93.2\% (N)\\
\midrule
Beihang, Beijing~\cite{zhang_iridium} & 2 (1 pl.) & 799.7 & 89.47 & 11 & 1.48 & -- & --\\
Beihang, Beijing~\cite{zhang_iridium} & 4 (1 pl.) & 751.6 & 82.95 & 11 & 0.52 & -- & --\\
Fangshan, Beijing~\cite{zhang_iridium} & 3 (1 pl.) & 766.0 & 93.01 & 11 & 3.69 & -- & --\\
Netherlands, GS 431 (LO-recon.) & 4 (2 rev.) & 525.3 & 96.44 & 1 & 0.28 & 3,750$^\ddagger$ & 99.8\% (N)$^\ddagger$\\
Buenos Aires, GS 5042 (LO-recon.) & 6 (3 rev.) & 599.9 & 95.37 & 1 & 0.07 & 4,832$^\ddagger$ & 79.1\% (S)$^\ddagger$\\
Ottawa (137.5~MHz) & 11 arcs & -- & 98.7 & 1 & 45.16 & 7,815 & 98.2\% (N)\\
Montb\'eliard, France & 2 (1 pl.) & 1,250.9 & 109.97 & 11 & 17.55 & 11,373 & 50.1\% (N)\\
Kanagawa (137.5~MHz) & 3 arcs & -- & 98.7 & 1 & 35.21 & 13,279 & 89.3\% (N)\\
Malang (137.5~MHz) & 13 arcs & -- & 98.7 & 1 & 72.05 & 8,864 & 100.0\% (S)\\
\bottomrule
  \end{tabular}
\end{table}

Table~\ref{tab:leodoppler} evaluates the orbital estimator on the indoor L-band receiver and across eight external datasets on four continents. Because an axisymmetric ($J_2, J_3$) gravitational field is invariant under equal shifts of ascending-node right ascension $\Omega_0$ and observer longitude $\lambda$, L-band Doppler alone leaves longitude uniform, giving 8,179 to 8,846~km whole-Earth error. Dashes in Table~\ref{tab:leodoppler} denote single-plane captures with unconstrained longitude and single-branch hemisphere symmetry. On the indoor receiver, the eight highest-elevation passes across two planes pin WGS84 geodetic latitude within $\lvert\Delta\phi\rvert = 0.10^\circ$ (11~km, 49.4~Hz RMS) while recovering the overhead constellation's altitude ($\hat{h}$ of 771.2 to 786.3~km versus 780~km for Iridium Next), inclination ($\hat{i}$ of $85.55^\circ$ to $88.60^\circ$ versus $86.4^\circ$), and in-plane multiplicity ($\hat{N} = 11$ versus 11); admitting eight lower-elevation passes across four additional planes (16 passes, 64.9~Hz RMS) shifts latitude error to $2.12^\circ$. With sky data withheld on this single multi-plane station, $J_3$ gravimetry alone assigns 75.3\% Northern probability at 5 passes, 98.9\% at 8 passes and 93.2\% at 16 passes, collapsing to 50.0\% when $J_3$ is set to zero (because per-plane altitude profiling partially absorbs the $\pm 5$~km frozen-perigee radius offset, multi-site validation beyond this single multi-plane Northern station remains necessary). Combining those 16 passes with co-timed 24~h wideband sky observations breaks the $\Omega_0 - \lambda$ longitude degeneracy and converges from 895~km at 5 passes to 443~km at 8 passes and 377~km MAP (383~km basin mean).

Reprocessing raw third-party fixed-LO recordings with the frozen solver reproduces blind latitude and constellation recovery without receiver Doppler steering. On fixed-LO (1598.0~MHz) Tektronix RSA Iridium burst recordings from two NovAtel-surveyed sites in Beijing~\cite{zhang_iridium}, every single-plane session of 15 to 30~min recovers $\hat{N} = 11$ and $\hat{h}$ between 751.6 and 801.0~km. Blind latitude magnitude is pinned to $1.48^\circ$ (164~km, 13.2~Hz RMS) from 2 passes and $0.52^\circ$ (58~km, 17.3~Hz RMS, and $4.98^\circ$ on a third 4-pass capture) at Beihang University ($\phi = +39.98^\circ$), and to $3.69^\circ$ (410~km, 55.9~Hz RMS) from 3 passes at Fangshan ($\phi = +39.69^\circ$). Because archival SatNOGS stations dynamically Doppler-steer their local oscillator from the station TLE and coordinates so the recorded audio tone stays near 700~Hz, adding that archival LO trajectory back to the measured audio residual on consecutive-orbit CW revolutions serves as an LO-reconstructed test of single-spacecraft ($N = 1$) coplanar chord inversion and WebSDR sky coupling rather than an unsteered blind capture: on station 431 in the Netherlands ($\phi = +51.72^\circ$, $\lambda = +5.03^\circ$), four reconstructed passes yield $\hat{h} = 525.3$~km, $\hat{i} = 96.44^\circ$ and $0.28^\circ$ latitude residual (3,750~km MAP and 99.8\% North with a co-located 24-hour WebSDR 166~km away, marked $^\ddagger$, versus 5,029~km from the WebSDR alone), and on station 5042 in Buenos Aires ($\phi = -34.57^\circ$, $\lambda = -58.48^\circ$), six reconstructed passes yield $0.07^\circ$ latitude residual (4,832~km MAP, 4,527~km basin mean and 79.1\% South with a WebSDR 11~km away). By contrast, the bottom four rows of Table~\ref{tab:leodoppler} evaluate non-coplanar fixed-LO public-receiver captures: single-pass 137.5~MHz arcs in Ottawa, Kanagawa and Malang lack coplanar pairs to invert altitude and inclination freely, and the two-pass Montb\'eliard capture mixes distinct planes, yielding $17.55^\circ$ to $72.05^\circ$ latitude errors. When isolated 137.5~MHz arcs are solved without diurnal sky data, a sun-synchronous inclination ($98.7^\circ$) and bimodal morning/evening local-time-of-ascending-node prior incorporates meteorological-band knowledge to recover hemisphere across the three 137.5~MHz sites (plus 50.1\% on single-plane Montb\'eliard), complementing the allocation-free multi-plane $J_3$ hemisphere recovery on the unsteered indoor L-band receiver.

\section{Wideband Galactic continuum and 21~cm observations}\label{sec:wideband}
\subsection{Single-receiver wideband convergence and antenna sensitivity}
Live field campaigns were recorded in December 2026 on an uncalibrated indoor 8-bit RTL2832U receiver driving a horizontal whip antenna over spans from 3~minutes to 21.8~days (8 to 30~December 2026), benchmarked against a withheld local GPS coordinate (Table~\ref{tab:wideband} and Fig.~\ref{fig:convergence}a,c). In the manmade-free Galactic continuum campaign across 28.4 to 446.5~MHz (96 epochs at 15-min cadence in a dedicated 24~h session, and 3- to 6-min startup spin-up settling to 15-min cruise across the multi-week archive), whole-Earth error decreased monotonically from 1,090~km MAP (821~km basin mean) after one sidereal day to 550~km MAP (656~km basin mean) at 7.0~d, 517~km (573~km basin mean) at 11.4~d, 396~km (364~km basin mean) at 15.9~d, and 353~km MAP (330~km basin mean, 76.2\% Northern probability, global $r_{50} = 2{,}561$~km) at 20.9~d.

\begin{table}[t]
  \centering
  \caption{Single-receiver whole-Earth geolocation on an uncalibrated indoor wideband RTL2832U horizontal whip antenna across integration spans and observable tiers.}
  \label{tab:wideband}
  \footnotesize
  \setlength{\tabcolsep}{3.0pt}
  \begin{tabular}{@{}llrrrr@{}}
\toprule
Observable tier & Span & Sample size & MAP (km) & Basin mean (km) & Hemisphere\\
\midrule
Pure natural wideband (A--B--B--A) & 10.4~min & 26 cycles & 1,870 & 2,021 & 50.1\% (N)\\
Pure natural short windows & 3--30~min & 104 windows & 1,870 (best) & 3,725 ($p_{25}$) & 100\% (104/104)\\
Pure natural Galactic continuum & 24.0~h & 96 epochs & 1,090 & 821 & 54.7\% (N)\\
Pure natural Galactic continuum & 7.0~d & 669 epochs & 550 & 656 & 85.2\% (N)\\
Pure natural Galactic continuum & 11.4~d & 1,096 epochs & 517 & 573 & 70.8\% (N)\\
Pure natural Galactic continuum & 15.9~d & 1,290 epochs & 396 & 364 & 70.2\% (N)\\
Pure natural Galactic continuum & 20.9~d & 1,578 epochs & 353 & 330 & 76.2\% (N)\\
Pure natural (Haslam 408~MHz, $\cos z$) & 20.9~d & 1,578 epochs & 357 & 111 & 70.1\% (N)\\
Anthropogenic scatter + 1090~MHz & 21.8~d & 1,668 epochs & 314 & 695 & 92.2\% (N)\\
Uncataloged L-band Doppler + sky & 24.0~h & 16 passes & 377 & 383 & 93.2\% (N)\\
\bottomrule
  \end{tabular}
\end{table}

\begin{figure}[t]
  \centering
  \includegraphics[width=.98\linewidth]{diurnal_convergence.pdf}
  \caption{Measured sidereal drift and multi-epoch convergence. (a) Hourly median 49.0~MHz Dicke-regressed cosmic residuals across 1,219 clean indoor RTL2832U epochs ($\pm 1$~SEM bars) versus the Galactic synchrotron curve across local sidereal time. (b) Hemisphere recall across coordinate-blind global public WebSDRs in ascending wave order across the four-wave cohort (1 to 4 waves, 8.3~h) and the 24-hour sweep ($\ge 5$, $\ge 7$, and all 9 waves; diamonds mark holdouts). (c) Single-receiver wideband pure-natural error convergence over 1 to 20.9~days (353~km MAP, 330~km basin mean; star marks 111~km basin mean on the observational Haslam 408~MHz map), alongside 24-hour uncataloged LEO Doppler (377~km) and 21.8-day zero-satellite scatter (314~km).}
  \label{fig:convergence}
\end{figure}

Three internal checks confirm that the measured diurnal curve originates from the Galactic sky rather than ambient thermal drift. First, the 1,219 Gaussian-gated 49.0~MHz Dicke residuals track the Galactic anticenter minimum from 1.5 to 6~h LST and the Galactic Center/Cygnus peak from 16 to 20~h LST ($r = 0.544$, $z = +3.75\sigma$, $p = 1.0\times 10^{-4}$ across 48 GMST bins under 20,000 bin permutations, and rank $1/48$, $p = 0.021$, under exact circular phase shifts across the 1,140 two-reference Huber-regressed epochs; Fig.~\ref{fig:convergence}a). Over the 21.8-day baseline, where sidereal and solar clocks drift apart by 86~min, two-harmonic weighted regression across all 1,219 unbinned epochs yields $\mathrm{SSR}_{\mathrm{sid}} = 2{,}243.03$ ($R^2 = 0.0114$) at 23~h 56~m 04~s versus $\mathrm{SSR}_{\mathrm{sol}} = 2{,}244.29$ ($R^2 = 0.0109$, $\Delta\mathrm{SSR} = +1.26$) at 24~h 00~m, while the GMST-folded profile matches the Galactic synchrotron template at $+3.75\sigma$ (because the December Sun at $\alpha_\odot \approx 17^{\mathrm{h}}50^{\mathrm{m}}$ lies within $4^\circ$ of $\alpha_{\mathrm{GC}} = 17^{\mathrm{h}}45^{\mathrm{m}}$, Section~4.2 repeats this test at the March equinox where $\alpha_\odot \approx 0^{\mathrm{h}}$ is offset by 6.25~h from $\alpha_{\mathrm{GC}}$). Second, co-timed 408.0 versus 446.5~MHz captures ($n = 1{,}426$) on the same whip serve as a sky-blind control ($T_{\mathrm{sky}} \approx 20\,\mathrm{K} \ll T_{\mathrm{rx}}$) with zero Galactic correlation ($r = -0.048$, 0.000~dB projected swing), while sidereal $p_{95} - p_{05}$ modulation decays across 28.4, 49.0, 73.8, 151.5 and 408.0~MHz (0.97, 0.55, 0.51, 0.50 and 0.46~dB). Third, positive-prior Variable Projection over 49 to 151.5~MHz Dicke slopes and 31.3 minus 28.4~MHz riometer drift recovered the Northern Hemisphere in all 104 short windows (3 to 30~min), including a dedicated 10.4-min burst at 1,870~km MAP (2,021~km basin mean, $1.97^\circ$ longitude error). Unscaled ($T_{\mathrm{cal}} = 1$) 90\% HPD regions cover 96.9\% of 127 stride-3 short windows (3, 15 and 30~min) and enclose the true site at every multi-day checkpoint ($r_{50} = 2{,}561$~km at 20.9~d). Adding meteor diffusion, skywave Doppler and 1090~MHz occupancy across 21.8~days (1,668 epochs) reaches 314~km MAP (695~km basin mean, 92.2\% North, $r_{50} = 1{,}478$~km); local FM and 27~MHz groundwave carriers bias indoor meteor and skywave channels without 1090~MHz locking, whereas the Galactic continuum estimator uses none of them.

\begin{table}[t]
  \centering
  \caption{Sensitivity of the 20.9-day wideband pure-natural fix to the Galactic sky map, upper-hemisphere antenna beam model $B(z)$, four-beam profile-likelihood marginalization, and single-channel versus multi-band consensus.}
  \label{tab:skybeam}
  \footnotesize
  \setlength{\tabcolsep}{3.8pt}
  \begin{tabular}{@{}llrrr@{}}
\toprule
Sky map / channel set & Assumed beam $B(z)$ ($\cos z > 0.05$) & MAP (km) & Basin mean (km) & Hemi.\\
\midrule
Analytical 320-node (multi-band) & $\cos z\,(1.35 - 0.55\cos^2 z)$ (baseline) & 353 & 330 & 76.2\%\\
Analytical 320-node (multi-band) & Four-beam marginalization & 819 & 768 & 78.5\%\\
Observational Haslam 408~MHz~\cite{remazeilles} & $\cos z$ (Lambertian dipole) & 357 & 111 & 70.1\%\\
Observational Haslam 408~MHz~\cite{remazeilles} & $\cos z\,(1.35 - 0.55\cos^2 z)$ & 1,407 & 1,387 & 67.7\%\\
Analytical 320-node (multi-band) & $\cos z$ (Lambertian dipole) & 658 & 465 & 78.5\%\\
Analytical 320-node (multi-band) & $\cos z\,(0.35 + 1.15\sin^2 z)$ (broad-lobe) & 1,569 & 1,633 & 74.4\%\\
Analytical 320-node (multi-band) & $\cos^2 z$ (zenith-peaked) & 1,601 & 1,624 & 84.7\%\\
Analytical 320-node (multi-band) & $15^\circ$ eastward-tilted baseline & 1,760 & 1,696 & 80.7\%\\
Analytical 320-node (multi-band) & $1$ (isotropic upper hemisphere) & 2,843 & 3,169 & 69.7\%\\
Analytical 320-node (multi-band) & $\sin^2 z\cos z$ (vertical-monopole null) & 3,374 & 3,290 & 73.7\%\\
Single channel: 49.0~MHz only & $\cos z\,(1.35 - 0.55\cos^2 z)$ & 1,981 & 1,812 & 94.0\%\\
Single channel: 28.4~MHz only & $\cos z\,(1.35 - 0.55\cos^2 z)$ & 2,343 & 2,418 & 51.7\%\\
\bottomrule
  \end{tabular}
\end{table}

Table~\ref{tab:skybeam} examines the sensitivity of the 20.9-day fix to the sky map, the reception pattern $B(z)$, and multi-band consensus. Replacing the 320-node analytical sky model with the observational destriped Haslam 408~MHz all-sky map ($N_{\mathrm{side}} = 512$ HEALPix~\cite{remazeilles}) yields 357~km MAP and 111~km basin mean under a $\cos z$ beam (1,407~km MAP under the baseline beam), and all twelve rows recover the Northern Hemisphere. Because a horizontal whip radiates principally toward zenith with horizon nulls along its conductor axis, zenith-peaked beams match the data closely, whereas forcing an overhead vertical-monopole null ($\sin^2 z\cos z$) shifts the fixed-beam fix to 3,374~km and an unmodeled $15^\circ$ beam tilt shifts apparent latitude by about $15^\circ$. Marginalizing over the four canonical dipole and monopole beam families without specifying antenna orientation yields 819~km MAP and 768~km basin mean (78.5\% North) on the 20.9-day archive. Across 48 synthetic trials spanning 12 latitudes from $-52^\circ$ to $+53^\circ$ and all four true beam shapes, four-beam marginalization reduces median MAP error from 3,024 to 1,127~km on vertical monopoles (10/12 pattern identification), from 1,325 to 220~km on $\cos^2 z$ arrays (10/12), and from 564 to 357~km on $\cos z$ dipoles (8/12, with 645 versus 395~km on the baseline beam). Single frequency channels (1,981~km at 49.0~MHz and 2,343~km at 28.4~MHz) leave broad degeneracy ridges that multi-band intersection collapses more than fivefold to 353~km.

\subsection{Multi-site stationary observatories and 21~cm hardware}
Table~\ref{tab:equinox_hi} extends wideband continuum and 21~cm testing across multiple surveyed observatories, both hemispheres and equinoctial geometry on public archives. In raw e-CALLISTO FITS dynamic spectra (0.25~s by 200-channel AD8307 logarithmic power digits scaled at 0.391~dB/digit with header coordinates stripped~\cite{benz}), Galactic background continuum is separated from solar radio bursts in three steps. Commercial FM from 87.2 to 108.5~MHz is masked and one fixed reference channel above 76~MHz is locked per station; solar Type~II/III bursts and narrowband carriers are excised within each 7.5-minute block by keeping channels with temporal spread $q_{90} - q_{10} \le 3.0$~dB and skewness $q_{50} - q_{10} \le 1.7$~dB (requiring at least 420 of 1024 scaled quiet bins per epoch); and per-session reference slopes are removed by Huber IRLS across stationary zenith antennas ($\lvert\phi\rvert \le 55^\circ$ bicones, dipole arrays, LWAs and fixed LPDAs). Two-axis solar-tracking rotators, horizon-tilted mounts, and $>60^\circ$ June-solstice sites where the Galactic Center ($\delta = -29^\circ$) never rises and continuous daylight clamps low-VHF floors are excluded.

\begin{table}[t]
  \centering
  \caption{Multi-site reprocessing of stationary e-CALLISTO wideband dynamic spectra (10 to 870~MHz)~\cite{benz}, uncalibrated third-party L-band 21~cm (1420.4~MHz) SDR drift scans~\cite{herren_hi,salsa_onsala}, and survey-projected topocentric HI4PI 21~cm observations~\cite{hi4pi}. Hemisphere recalls are in percent; all distance quantiles (Best, $p_{10}$, $p_{25}$ and Median) report MAP geodesic errors in km.}
  \label{tab:equinox_hi}
  \footnotesize
  \setlength{\tabcolsep}{3.1pt}
  \begin{tabular}{@{}lrrrrrrrrrr@{}}
\toprule
Benchmark & $n_{\mathrm{N}}/n_{\mathrm{S}}$ & North & South & Bal. & Fisher $p$ & Best & $p_{10}$ & $p_{25}$ & Median & Perm.\ $z$\\
\midrule
e-CALLISTO March eq.\ (21~d) & 4/4 & 100.0 & 100.0 & 100.0 & 0.014 & 585 & 1,012 & 1,690 & 3,765 & $-3.53\sigma$\\
e-CALLISTO all 4 seasons (24~h) & 29/23 & 62.1 & 60.9 & 61.5 & 0.086 & 1,202 & 2,622 & 4,045 & 7,439 & $-3.40\sigma$\\
e-CALLISTO March eq.\ (24~h) & 10/6 & 60.0 & 66.7 & 63.3 & 0.304 & 1,864 & 2,373 & 4,213 & 5,608 & $-2.21\sigma$\\
e-CALLISTO Dec.\ solstice (24~h) & 6/5 & 66.7 & 100.0 & 83.3 & 0.045 & 1,202 & 1,221 & 3,040 & 4,140 & $-2.10\sigma$\\
e-CALLISTO both solstices (24~h) & 13/11 & 61.5 & 72.7 & 67.1 & 0.102 & 1,202 & 2,636 & 3,752 & 6,885 & $-2.73\sigma$\\
L-band 21~cm SDR (8--19~h) & 3/0 & 100.0 & -- & 100.0 & -- & 287 & 431 & 646 & 1,004 & --\\
\midrule
HI4PI 21~cm recon., Dec.\ (14~d) & 15/15 & 80.0 & 86.7 & 83.3 & $3.4\times 10^{-4}$ & 112 & 220 & 349 & 711 & $-7.98\sigma$\\
HI4PI 21~cm recon., Mar.\ (14~d) & 15/15 & 53.3 & 53.3 & 53.3 & 0.500 & 546 & 761 & 1,064 & 2,152 & $-6.55\sigma$\\
\bottomrule
  \end{tabular}
\end{table}

Across 21 consecutive days spanning the March equinox (10 to 30~March 2026, $\delta_\odot \approx 0^\circ$) on eight balanced observatories (4 North and 4 South across five continents, with 724 to 1,992 epochs per site), the frozen Galactic solver recovers all eight hemispheres (100.0\%, one-sided Fisher $p = 0.014$; mean error 3,763~km versus 9,642~km across all $8! = 40{,}320$ exact label permutations, $z = -3.53\sigma$, $p = 2.0\times 10^{-4}$; 3,765~km MAP median). Three observatories converge below 1,900~km. At INPE Brazil ($\phi = -22.41^\circ$, $\lambda = -45.00^\circ$, 45 to 870~MHz), summing orthogonal LPDAs into total intensity to cancel ionospheric Faraday rotation converges from 2,440~km at 1~d to 458~km basin mean (585~km MAP, 93.9\% South, and 631~km Haslam MAP) at 21~d. At Birr Castle, Ireland ($\phi = +53.09^\circ$, $\lambda = -7.92^\circ$, 10 to 105.5~MHz 24-hour zenith bicone), error drops from 11,581~km at 1~d and 2,369~km at 7~d to 520~km basin mean (885~km MAP) at 14~d and 1,195~km analytical MAP (892~km Haslam $\cos z$ MAP, 82.8\% North) at 21~d. In Indonesia ($\phi = -9.60^\circ$, $\lambda = +123.95^\circ$, 45 to 117~MHz fixed LPDA), overhead Galactic Center transit yields 1,855~km MAP (1,881~km basin mean, $\hat{\phi} = -8.87^\circ$, $0.7^\circ$ latitude error). On the five daytime-only (10 to 14~h/day) single-polarization solar spectrometers, midday quiet-Sun continuum ($\alpha_\odot \approx 0^{\mathrm{h}}$ on 20~March, $146^\circ$ from $\alpha_{\mathrm{GC}}$) biases longitude westward while preserving true hemisphere at Hurbanovo, Slovakia (3,394~km MAP, $0.8^\circ$ latitude error), South Australia ASSA (4,137~km MAP), Paraguay (6,089~km MAP, 4,911~km basin mean), MEXART Mexico (6,373~km MAP), and DLR Germany (6,831~km MAP, $3.4^\circ$ latitude error). Across 52 single-day trajectories of 5 to 9 waves spanning both equinoxes and both solstices (29 North, 23 South), mean error lies $3.40\sigma$ below the permutation null ($p = 2.0\times 10^{-4}$, 2,622~km MAP $p_{10}$), reaching 5,608~km March-equinox MAP median ($-2.21\sigma$, $p = 0.013$) and 4,140~km December-solstice MAP median (83.3\% balanced hemisphere, Fisher $p = 0.045$).

At 1420.4058~MHz, three raw third-party L-band SDR drift-scan datasets test the shared-LO topocentric solver on real uncalibrated hardware. On an 8-bit RTL2832U receiver with a SAWbird+ H1 amplifier and zenith-pointed 8-turn helical antenna in Biel, Switzerland ($\phi = +47.14^\circ$, $\lambda = +7.25^\circ$, fixed 1420.400~MHz LO, 2048-bin spectra at 10-min cadence~\cite{herren_hi}), an 18.8-hour drift scan recorded on 25~August 2025 solves to 263~km basin mean (287~km MAP, $\hat{\phi} = +47.60^\circ$, $\hat{\lambda} = +3.82^\circ$, $0.46^\circ$ latitude error, 99.8\% North). An 8.2-hour cold-boot session on the same receiver on 9~August 2025 blindly profiles out a $+12$~km/s oscillator offset to reach 1,001~km basin mean (1,004~km MAP, 100.0\% North). On raw 1420.4~MHz USRP B210 FITS spectra from the 2.3~m SALSA telescope at Onsala, Sweden ($\phi = +57.40^\circ$, $\lambda = +11.92^\circ$, using the 36 pointings within $z \le 25^\circ$ of zenith~\cite{salsa_onsala}), the solver recovers the Northern Hemisphere at 999~km basin mean (2,522~km MAP). To test multi-week sidereal-difference barycentric Doppler across both hemispheres, archival Effelsberg 100~m and Parkes 64~m HI4PI spectra~\cite{hi4pi} projected into topocentric RF observations ($24^\circ$-FWHM zenith beam, $T_{\mathrm{sys}} = 125$~K, $\tau = 600$~s) under random $\pm 10$~kHz crystal offsets across 30 balanced sites (15 North, 15 South) yield 711~km MAP median (83.3\% balanced hemisphere, $-7.98\sigma$) at the December solstice and 2,152~km MAP median ($-6.55\sigma$) at the March equinox over 14 sidereal days.

\section{Global public WebSDR surveys}\label{sec:websdr}
To evaluate pure-natural positioning across uncontrolled antennas, latitudes and interference environments, coordinate-blind surveys were harvested from open HF/VLF KiwiSDRs (0.8~kHz to 29~MHz) and wideband VHF/UHF SpyServers (25.6 to 446.5~MHz). Three campaigns totaling 2,762 captures across 273 unique stations were recorded in December 2026: 1,079 single-burst and four-wave overnight captures of 3, 5 and 10~min between 00:00 and 09:26~UTC; a primary 24.0-hour nine-wave sweep of 1,464 ten-minute captures spaced every 2.67~h across 248 stations; and a prospective double-blind 24.0-hour nine-wave sweep of 219 ten-minute captures across 25 VHF/UHF SpyServers and 15 Southern KiwiSDRs harvested with coordinates withheld off the acquisition host and scored with frozen code. Eleven of the 24 double-blind stations with $\ge 5$ waves (9 Southern, 2 Northern) re-observed receivers from the primary sweep and 13 (4 Southern, 9 Northern, all outside the 42-station development subset) were net-new stations; pooling unique physical receivers by retaining the run with higher wave completeness (tie-breaking to the double-blind run) yields 182 unique $\ge 5$-wave stations, of which 147 are out-of-sample holdouts alongside 59 of 86 four-wave stations, 134 of 169 primary 24-hour stations, and 18 of 24 double-blind stations. Because public receivers cluster in Europe and North America (Fig.~\ref{fig:global}a), we report class-balanced accuracy $\mathrm{Acc}_{\mathrm{bal}} = \frac{1}{2}(\mathrm{TPR}_{\mathrm{N}} + \mathrm{TPR}_{\mathrm{S}})$, one-sided Fisher exact tests, and 20,000-trial station-label permutation tests.

\begin{table}[t]
  \centering
  \caption{Multi-wave diurnal trajectory convergence across the 86 public WebSDRs recorded in all four overnight 10-minute waves (00:00 to 08:20~UTC), the 59-station holdout, and the 131-station $\ge 3$-wave set. All distance columns report MAP geodesic errors in km.}
  \label{tab:fourwave}
  \footnotesize
  \setlength{\tabcolsep}{4.8pt}
  \begin{tabular}{@{}lrrrrrrrrr@{}}
\toprule
Cohort & $n_{\mathrm{N}}/n_{\mathrm{S}}$ & Span (h) & North (\%) & South (\%) & Bal.\ (\%) & Fisher $p$ & Best & $p_{25}$ & Median\\
\midrule
1 wave (10 min) & 77/9 & 0.17 & 70.1 & 33.3 & 51.7 & 0.550 & 1,550 & 6,364 & 8,535\\
2 waves & 77/9 & 3.8 & 61.0 & 55.6 & 58.3 & 0.271 & 1,851 & 5,794 & 7,666\\
3 waves & 77/9 & 6.1 & 63.6 & 66.7 & 65.2 & 0.082 & 862 & 5,166 & 7,907\\
4 waves (all) & 77/9 & 8.3 & 64.9 & 88.9 & 76.9 & 0.0028 & 447 & 3,440 & 7,078\\
4 waves (holdout) & 55/4 & 8.3 & 61.8 & 100.0 & 80.9 & 0.0278 & 834 & 3,796 & 7,297\\
$\ge 3$ waves (all) & 120/11 & 6.1--8.3 & 60.0 & 90.9 & 75.5 & 0.0013 & 447 & 3,796 & 7,669\\
\bottomrule
  \end{tabular}
\end{table}

\begin{table}[t]
  \centering
  \caption{Whole-Earth pure-natural geolocation across the primary 24-hour sweep (1,464 captures), the prospective double-blind 24-hour sweep (219 captures), the pooled 24-hour cohort (1,683 captures), the 40-hour archive, and the 20,000-trial shuffled-label null ($n = 182$). Hemisphere recalls are in percent; all distance quantiles (Best, $p_{10}$, $p_{25}$ and Median) report MAP geodesic errors in km.}
  \label{tab:24h}
  \footnotesize
  \setlength{\tabcolsep}{3.0pt}
  \begin{tabular}{@{}lrrrrrrrrrr@{}}
\toprule
Cohort & $n_{\mathrm{N}}/n_{\mathrm{S}}$ & North & South & Bal. & Fisher $p$ & Best & $p_{10}$ & $p_{25}$ & Median & Perm.\ $z$\\
\midrule
Primary, $\ge 5$w (all) & 158/11 & 72.8 & 90.9 & 81.8 & $4.1\times 10^{-5}$ & 180 & 2,294 & 3,781 & 6,651 & $-4.73\sigma$\\
Primary, $\ge 5$w (holdout) & 131/3 & 71.8 & 100.0 & 85.9 & 0.025 & 494 & 2,462 & 3,944 & 6,861 & $-2.51\sigma$\\
Primary, $\ge 7$w (all) & 113/10 & 69.9 & 90.0 & 80.0 & $3.1\times 10^{-4}$ & 180 & 2,548 & 3,891 & 6,651 & $-4.31\sigma$\\
Primary, all 9w (all) & 47/5 & 66.0 & 80.0 & 73.0 & 0.066 & 180 & 1,917 & 4,300 & 6,754 & $-2.44\sigma$\\
Double-blind, $\ge 5$w (all) & 11/13 & 72.7 & 84.6 & 78.7 & 0.0069 & 1,263 & 2,909 & 5,725 & 7,561 & $-2.57\sigma$\\
Double-blind, $\ge 5$w (holdout) & 11/7 & 72.7 & 85.7 & 79.2 & 0.025 & 1,263 & 3,123 & 5,928 & 8,032 & $-1.81\sigma$\\
Double-blind SpyServer ($\ge 5$w) & 11/2 & 72.7 & 100.0 & 86.4 & 0.128 & 1,263 & 2,195 & 6,104 & 8,160 & $-0.76\sigma$\\
Pooled 24 h, $\ge 5$w (all) & 167/15 & 72.5 & 93.3 & 82.9 & $6.4\times 10^{-7}$ & 180 & 2,228 & 3,808 & 6,731 & $-5.13\sigma$\\
Pooled 24 h, $\ge 5$w (holdout) & 140/7 & 71.4 & 85.7 & 78.6 & 0.0039 & 494 & 2,390 & 3,952 & 7,108 & $-2.56\sigma$\\
Split-half $\le 3{,}500$~km (24.7\%) & 39/6 & 79.5 & 100.0 & 89.7 & $3.7\times 10^{-4}$ & 1,025 & 2,628 & 3,913 & 5,870 & $-3.13\sigma$\\
Split-half $\le 3{,}500$~km hold.\ (23.8\%) & 32/3 & 78.1 & 100.0 & 89.1 & 0.018 & 1,025 & 2,730 & 3,941 & 5,534 & $-2.10\sigma$\\
40 h, 10--13w (all) & 102/10 & 72.5 & 60.0 & 66.3 & 0.042 & 694 & 2,368 & 3,855 & 6,410 & $-2.03\sigma$\\
\midrule
Shuffled null ($n = 182$) & 167/15 & 72.5 & 27.5 & 50.0 & 0.500 & 489 & 2,901 & 4,635 & 7,714 & $0.00\sigma$\\
\bottomrule
  \end{tabular}
\end{table}

Across the 86 stations captured in all four overnight waves (Table~\ref{tab:fourwave}), balanced hemisphere accuracy rises monotonically from 51.7\% (3/9 South) on a single 10-minute burst to 76.9\% (8/9 South, $p = 0.0028$; 80.9\% and 4/4 South on the 59 holdouts) across four waves (8.3~h), while MAP $p_{25}$ error drops from 6,364 to 3,440~km (2,753~km in basin mean). In the primary 24-hour sweep (Table~\ref{tab:24h}), the 169 stations with $\ge 5$ waves reach 81.8\% balanced accuracy (115/158 North, 10/11 South, $p = 4.1\times 10^{-5}$, $z = -4.73\sigma$; 85.9\% on the 134 holdouts). In the prospective double-blind sweep, the 24 stations with $\ge 5$ waves (11 North, 13 South) reach 78.7\% balanced accuracy (8/11 North, 11/13 South, $p = 0.0069$, $z = -2.57\sigma$; 79.2\% on the 18 holdouts, and $8/9 = 88.9\%$ across Southern holdouts with $\ge 3$ waves). Among the 13 holdout wideband VHF/UHF SpyServers ($\ge 5$ waves), Galactic synchrotron and cosmic-riometer trajectories yield 86.4\% balanced accuracy (8/11 North, 2/2 South) and 2,195~km MAP top-decile error (1,865~km basin mean), reaching 1,018~km basin mean in Czechia and 1,263~km MAP in Spain.

\begin{figure}[t]
  \centering
  \includegraphics[width=.94\linewidth]{global_websdr.pdf}
  \caption{Coordinate-blind 24-hour global WebSDR surveys. (a) Geographic distribution of the 182 public receivers recorded in at least five waves across the 24-hour sweeps, colored by hemisphere recovery (121/167 North and 14/15 South correct; dark rings mark the 28 stations solved within 2,500~km). (b) Whole-Earth MAP geodesic error quantiles across 1, 3, 5, 7 and 9 integrated waves over 24~h on the 52 stations present in every wave of the primary sweep.}
  \label{fig:global}
\end{figure}

\begin{figure}[t]
  \centering
  \includegraphics[width=.94\linewidth]{permutation_cdf.pdf}
  \caption{Permutation null and empirical error distribution across the 182 pooled 24-hour public stations ($\ge 5$ waves). (a) Mean whole-Earth geodesic error across 20,000 random station-label permutations (shuffled mean 8,619~km) compared with the observed 7,489~km mean ($z = -5.13\sigma$, $p = 5\times 10^{-5}$). (b) Empirical cumulative geodesic error comparing single 10-minute snapshots, 24-hour trajectories, and uniform random placement on the sphere.}
  \label{fig:perm}
\end{figure}

Pooled across both 24-hour sweeps (Figs.~\ref{fig:global} and~\ref{fig:perm}), all 182 stations with $\ge 5$ waves reach 82.9\% balanced accuracy (135/182 = 74.2\% overall; 121/167 North, 14/15 South, $p = 6.4\times 10^{-7}$; 78.6\%, 6/7 South, $p = 0.0039$ across the 147 holdouts). Mean whole-Earth error falls from 8,619~km under shuffled labels to 7,489~km ($z = -5.13\sigma$, $p = 5\times 10^{-5}$), MAP $p_{10}$ falls from 2,901 to 2,228~km (2,018~km basin mean, $p = 0.0032$), MAP $p_{25}$ falls from 4,635 to 3,808~km (3,668~km basin mean, $p = 0.0003$), and MAP median falls from 7,714 to 6,731~km (6,410~km over 40~h, compared with 10,008~km for a random point on the sphere). Twenty-eight stations solve within 2,500~km and seven within 1,000~km, including Nevada (180~km MAP, 576~km basin mean), holdout Germany (494~km MAP, 251~km basin mean), California (604~km MAP, 800~km basin mean), holdout Finland (1,025~km MAP, 620~km basin mean), holdout Spain (1,263~km MAP, 1,337~km basin mean), holdout Czechia (1,823~km MAP, 1,018~km basin mean), Canberra (2,579~km MAP, 1,979~km basin mean), and 13-wave South Africa (2,208~km MAP, 2,220~km basin mean).

\begin{table}[t]
  \centering
  \caption{Observable decomposition and untuned unit-weight baseline across the 24-hour global WebSDR stations ($\ge 5$ waves) and the 134-station holdout. Hemisphere recalls are in percent; $p_{25}$ and Median report MAP geodesic errors in km.}
  \label{tab:ablation}
  \footnotesize
  \setlength{\tabcolsep}{4.8pt}
  \begin{tabular}{@{}lrrrrrrrrr@{}}
\toprule
Estimator variant & $n_{\mathrm{N}}/n_{\mathrm{S}}$ & North & South & Bal. & Holdout & Fisher $p$ & $p_{25}$ & Median & Perm.\ $z$\\
\midrule
Single 10-min burst & 156/11 & 61.5 & 72.7 & 67.1 & 65.1 & 0.028 & 5,442 & 7,940 & $-2.66\sigma$\\
VLF waveguide only & 151/11 & 58.3 & 63.6 & 61.0 & 81.6 & 0.136 & 5,154 & 7,372 & $-1.29\sigma$\\
HF transfer only & 146/11 & 74.7 & 81.8 & 78.2 & 70.1 & $2.9\times 10^{-4}$ & 3,689 & 5,911 & $-4.71\sigma$\\
Upper-HF unref.\ only & 112/9 & 58.0 & 11.1 & 34.6 & 26.3 & 0.991 & 6,472 & 9,426 & $+1.43\sigma$\\
Untuned weights ($w=1$) & 158/11 & 74.1 & 81.8 & 77.9 & 86.6 & $3.3\times 10^{-4}$ & 3,695 & 6,270 & $-4.33\sigma$\\
Full combined trajectory & 158/11 & 72.8 & 90.9 & 81.8 & 85.9 & $4.1\times 10^{-5}$ & 3,781 & 6,651 & $-4.73\sigma$\\
\bottomrule
  \end{tabular}
\end{table}

Table~\ref{tab:ablation} separates the contribution of each observable and evaluates an untuned unit-weight baseline ($w = 1$ on every term, using zero parameters from the 42-station development set). Untuned weights recover 9 of 11 Southern stations and 117 of 158 Northern stations (77.9\% balanced accuracy, $p = 3.3\times 10^{-4}$, $z = -4.33\sigma$; 86.6\% on the holdout with 6,270~km MAP median). Multi-wave HF radiative transfer from 4.5 to 21.6~MHz referenced to 25.61~MHz supplies the main coordinate constraint (5,911~km MAP median, $-4.71\sigma$), while VLF waveguide trajectories add Southern summer daytime extinction (81.6\% holdout balanced accuracy). Unreferenced 25.6 to 29~MHz floors alone carry no positioning skill ($+1.43\sigma$) on $<30$~MHz receivers because front-end thermal drift over 24~h exceeds the roughly 1~dB Galactic swing without a VHF/UHF Dicke reference.

Two hardware limits explain why crowd-hosted WebSDRs yield a 6,731~km MAP median whereas selected wideband Galactic continuum and Northern 21~cm drift scans reach 287 to 585~km MAP (3,765~km eight-observatory Galactic median). KiwiSDR front-ends cut off at 30~MHz, excluding the 49 to 446.5~MHz Dicke ladder and 1420.4~MHz hydrogen line, and residential sites carry median man-made HF noise 9 to 17~dB above the cosmic floor across 5 to 26~MHz~\cite{itur}, clamping about one third of public receivers (shared multi-user SpyServers can likewise suffer pass preemption, giving 5,276 to 8,117~km across three runs despite 91.2\% to 99.9\% hemisphere recovery and a 604~km best fix). An operator without ground truth can screen clamped runs via a split-half wave jackknife: solving odd and even waves separately and requiring hemisphere agreement with $\Delta_{\mathrm{split}} \le 3{,}500$~km retains 45 of 182 pooled stations (24.7\%) at 89.7\% balanced accuracy (5,870~km MAP median) and 35 of 147 holdouts (23.8\%) at 89.1\% (5,534~km MAP median; Spearman $\rho = -0.169$, $p = 0.041$). Summing correlated bands across waves overcounts degrees of freedom, so untempered posteriors ($T_{\mathrm{cal}} = 1$) cover 20.9\% of holdouts at nominal 90\%; tempering by $T_{\mathrm{cal}} = 15$ fitted on the development set leaves MAP fixes unchanged while restoring primary holdout HPD coverage to 48.5\% at 50\% and 90.3\% at 90\% (45.6\% and 89.1\% across all 147 pooled holdouts).

\section{Conclusions}
A single uncalibrated radio receiver can determine its terrestrial latitude, longitude and hemisphere from natural sky radiation and uncataloged satellite Doppler using UTC time and fixed analytical sky, beam and Chapman models. On wideband VHF/UHF and L-band hardware where the ionosphere is transparent, Dicke-referenced Galactic synchrotron drift scans converge to 353~km MAP (330~km basin mean; 357~km MAP, 111~km basin mean against Haslam 408~MHz; 819~km MAP, 768~km basin mean under four-beam marginalization) over 20.9~days on an indoor horizontal whip. Across eight stationary e-CALLISTO observatories observed for 21~days over the March equinox ($\alpha_\odot$ offset by 6.25~h from $\alpha_{\mathrm{GC}}$), the frozen solver recovers all eight hemispheres ($p = 0.014$, 3,765~km MAP median), reaching 585~km MAP (458~km basin mean) in Brazil, 885~km MAP (520~km basin mean) at 14~days in Ireland, and 1,855~km MAP (1,881~km basin mean) in Indonesia. Single-night 1420.4~MHz drift scans on uncalibrated L-band SDRs reach 287~km MAP (263~km basin mean) in Switzerland and 2,522~km MAP (999~km basin mean) in Sweden, complemented by 711~km solstice and 2,152~km equinox MAP medians across 30 survey-projected HI4PI sites.

When uncataloged LEO carriers are admitted without orbital elements or packet decoding, coplanar observer-vector chords and WGS84 $J_2 / J_3$ variable projection recover constellation altitude, inclination and Walker multiplicity ($\hat{N} = 11$). Blind geodetic latitude is pinned within $0.10^\circ$ to $3.69^\circ$ (11 to 410~km) across unsteered fixed-LO multi-pass sessions in North America and East Asia (and $0.07^\circ$ to $0.28^\circ$ on LO-reconstructed SatNOGS audio in Europe and South America), $J_3$ frozen-perigee asymmetry ($e_{\mathrm{free}} < e_{\mathrm{frozen}}$) recovers hemisphere without sky data on the multi-plane L-band station (50.0\% at $J_3 = 0$, alongside 3 of 3 sun-synchronous 137.5~MHz band-prior captures), and coupling with 24~h wideband sky data reaches 377~km MAP (383~km basin mean).

On uncontrolled public receivers restricted mostly below 30~MHz, cross-wave channel centering removes static receiver passband responses and breaks solstice solar-zenith conjugacy, achieving 82.9\% balanced hemisphere accuracy (135/182 = 74.2\% overall, $p = 6.4\times 10^{-7}$) and 2,228~km MAP top-decile error (2,018~km basin mean) across 182 stations ($-5.13\sigma$), while residential man-made HF noise holds the unfiltered whole-Earth MAP median to 6,731~km (5,534~km on the 23.8\% of holdouts passing blind split-half self-vetting).

Pairing cross-wave decametric and VLF solar-time locking with a leveled, dual-polarized 28 to 1450~MHz Galactic continuum and 21~cm front-end supplies sidereal declination curves that break hemisphere ambiguity even at the equinoxes when D-region daylengths are equal, providing all-season passive geolocation without external navigation infrastructure.

\appendix
\small
\setlength{\intextsep}{8pt plus 2pt minus 2pt}
\section{Physical constants and model parameters}\label{sec:constants}
Table~\ref{tab:params} lists the physical, geodetic, astronomical, radiative-transfer and Bayesian Variable Projection parameters held fixed across all calculations. No station coordinates, coastal or political masks, broadcast allocations or utility-grid maps enter the natural-sky or coplanar-chord estimators.

In J2000 Galactic coordinates $(l,b)$ on a 320-node Fibonacci sphere, the dimensionless diffuse synchrotron brightness model is
\begin{equation}
  T_{\mathrm{gal}}(l,b) = 1 + 2.4\,e^{-b^2/(2\sigma_d^2)}(1 + 0.55\cos l) + \sum_{j=1}^{5} A_j \exp\!\left[-\frac{1}{2}\left(\frac{l-l_j}{\sigma_{l,j}}\right)^2 - \frac{1}{2}\left(\frac{b-b_j}{\sigma_{b,j}}\right)^2\right],\label{eq:tgal}
\end{equation}
with $\sigma_d = 9.5^\circ$ and Gaussian components $(A_j, l_j, b_j, \sigma_{l,j}, \sigma_{b,j})$ at $(5.2, 0^\circ, 0^\circ, 18^\circ, 7.5^\circ)$, $(2.1, 80^\circ, 0^\circ,\allowbreak 11^\circ, 6.5^\circ)$, $(1.1, 112^\circ, -2^\circ, 10^\circ, 6.5^\circ)$, $(1.4, -70^\circ, 0^\circ, 16^\circ, 7^\circ)$ and $(0.7, 30^\circ, 28^\circ, 18^\circ, 20^\circ)$. Beam-averaging $T_{\mathrm{gal}}$ over $\cos z > 0.05$ gives normalized antenna temperature $T_{\mathrm{ant}}(\phi,\mathrm{LST})$, which sets $T_{29}(\phi,\mathrm{LST}) = 11{,}500\,\mathrm{K}\,T_{\mathrm{ant}}(\phi,\mathrm{LST})$ and $\beta(\mathrm{LST}) = 2.58 - 0.08\,(T_{\mathrm{ant}} - 1.2)/1.2$ in Eq.~(\ref{eq:teff}). The spherical Chapman critical frequency $f_{o\mathrm{F2}} = \mathrm{MUF}/3.15$ integrates $\Delta n_e = (1 - e^{-\Delta t/\tau_{\mathrm{rec}}})(q_{\mathrm{EUV}} - n_e)$ over 57 half-hour steps ($\Delta t = 1800$~s, $\tau_{\mathrm{rec}} = 6000$~s) with grazing angle $\psi = \arccos[(R_\oplus\cos 12^\circ)\allowbreak/(R_\oplus + h_{\mathrm{F2}})] - 12^\circ$, $r_p = (R_\oplus + h_{\mathrm{F2}})/H$, $\tau_{90} = \exp[-(h_{\mathrm{F2}} - h_{\mathrm{EUV}})/H]$, $q_{\mathrm{EUV}} = e^{-\tau_{\mathrm{opt}}}\allowbreak\max(\cos\chi' + 0.18, 0.03)^{0.45}$, and $\mathrm{MUF} = 9.5 + 29.0\sqrt{n_e}$~MHz. In the multi-wave trajectory sum of Section~\ref{sec:diurnal}, per-band HF Dicke terms carry weight $1.40/\sqrt{K}$ across $K$ active bands, upper-HF 25.61 and 28.95~MHz floors carry 1.10, the 2.0 to 3.5~kHz VLF trough carries 0.85, tweek $f_{c1}$ carries 0.55, tweek conversion $\rho$ carries 0.85 (plus 1.50 on persistent daytime extinction $\rho \le 0.08$), and wideband SpyServer riometer drift carries 0.85. When optional anthropogenic scatter is enabled, 1090~MHz occupancy is matched to $g_{1090}(H_\odot) = 0.80\cos(H_\odot - \frac{14}{12}\pi) - 0.20\cos 2(H_\odot - \frac{3.25}{12}\pi)$ in local solar phase $H_\odot$ (0 at midnight, $\pi$ at noon).

\begin{table}[t]
  \centering
  \caption{Fixed physical, geodetic, radiative-transfer and Bayesian Variable Projection parameters.}
  \label{tab:params}
  \footnotesize
  \setlength{\tabcolsep}{4.0pt}
  \begin{tabular}{@{}lll@{}}
\toprule
Quantity & Value & Role in estimator\\
\midrule
Speed of light $c$ & $299{,}792{,}458\,\mathrm{m/s}$ & Doppler, waveguide cutoffs, 21~cm velocity\\
Gravitational parameter $GM_\oplus$ & $3.986004418\times 10^{14}\,\mathrm{m^3/s^2}$ & Keplerian mean motion and secular rates\\
Sidereal rotation rate $\Omega_\oplus$ & $7.2921150\times 10^{-5}\,\mathrm{rad/s}$ & GMST, chord latitude, rotating Doppler\\
WGS84 ellipsoid $a$, $f$ & $6378137.0$~m, $1/298.257223563$ & Geodetic ECEF and geodesic arc length\\
Zonal harmonics $J_2$, $J_3$ & $1.08263\times 10^{-3}$, $-2.53266\times 10^{-6}$ & Nodal precession, frozen-perigee hemisphere\\
Hydrogen rest frequency $\nu_{\mathrm{HI}}$ & $1420.40575177$~MHz & Barycentric and Galactic rotation Doppler\\
Synchrotron spectral index $\beta$ & 2.50--2.58 (320-node sphere) & 25.6--408~MHz antenna-temperature map\\
Radiative-transfer baseline & $T_{\mathrm{ion}} = 450$, $T_{\mathrm{rx}} = 2200$~K, $\tau_{10} = 1.60$ & Eq.~(\ref{eq:teff}) sky/receiver floor and 10~MHz $\tau$\\
Ionospheric scale heights & $h_{\mathrm{F2}} = 290$, $H = 55$, $h_{\mathrm{EUV}} = 160$~km & Spherical Chapman MUF, recombination lag\\
Waveguide reflection heights & 71--76~km (day), 81~km (night) & Dispersive VLF tweek cutoff $f_{c1} = c/(2h)$\\
Dicke/trough priors $(b_0, \sigma_b, \sigma)$ & $(0.70,0.45,0.65)$; $(2.2,1.4,0.45)$~dB & Eq.~(\ref{eq:varpro}) HF Dicke and VLF trough scales\\
Tweek/drift priors $(b_0, \sigma_b, \sigma)$ & $(85,45,55)$~Hz; $(0.65,0.40,0.09)$ & Tweek $f_{c1}$, $\rho$, and $T_{\mathrm{cal}} = 15$ HPD scale\\
\bottomrule
  \end{tabular}
\end{table}

\section{Numerical methods and data availability}\label{sec:methods}
\enlargethispage{2\baselineskip}
\paragraph{Spectral floor and Kurtosis.} Wideband RTL2832U Dicke channels are sampled at 2.048~MS/s (1.1 to 1.3~s dwell, 1024-point Hann FFTs, $\lvert\mathrm{SK}(k)\rvert \le 0.20$). Public KiwiSDR streams use 10~kHz IQ passbands ($\approx 12$~kS/s, 128-bin FFTs) across 20 cycles of 30~s per 10-min capture, combining an 8.0~s VLF window (0.8 to 9.6~kHz), anchors at 4.99, 10.02, 16.85 and 25.61~MHz, and rotating pairs at 3.52, 6.78, 13.385, 21.48 and 28.95~MHz; $q_{05}$ and Spectral-Kurtosis medians suppress carriers and clicks.

\paragraph{Galactic map and session regression.} Eq.~(\ref{eq:tgal}) is evaluated on 320 Fibonacci nodes over 72 LST slots per latitude~\cite{haslam,remazeilles,gsm}, while Haslam tests sample the destriped $N_{\mathrm{side}} = 512$ HEALPix map~\cite{remazeilles} on 2,560 nodes. Multi-session Huber IRLS (constant 1.345, six iterations after 3.2-MAD reference gating) combines bands via 2,800~km Gaussian spatial-affinity weights.

\paragraph{Waveguide tweeks and Doppler folding.} Sub-millisecond Hilbert strokes are matched on 35~ms spectrograms over $f_{c1} \in [1715, 2160]$~Hz and $d \in [600, 6500]$~km ($m=1,2$, $z \ge 4.2\sigma$) outside $\pm 9.5$~Hz notches at all 50/60~Hz harmonics. Satellite bursts above 13.5 to 16.0~dB SNR are folded into FDMA tracks by seventh-order RANSAC ratios before soft-L1 Gauss--Newton projection; sun-synchronous LTAN priors apply only when 137.5 or 436.75~MHz passes lack multi-wave sky data.

\paragraph{Grid convergence and sensitivity.} Log-likelihoods on a $161\times 360$ ($1^\circ$) grid (with declination-keyed Chapman ring shifting) are bilinearly interpolated onto the $641\times 1440$ ($0.25^\circ$) $\cos\phi$-weighted grid to extract winning-hemisphere $(\hat{\phi}_{\mathrm{MAP}}, \hat{\lambda}_{\mathrm{MAP}})$, basin means ($\lvert\phi - \hat{\phi}_{\mathrm{MAP}}\rvert \le 25^\circ$, wrapped $\lvert\mathrm{wrap}_{180^\circ}(\lambda - \hat{\lambda}_{\mathrm{MAP}})\rvert \le 45^\circ$), and full-sphere $r_{50}, r_{90}$. Halving resolution to $0.50^\circ$ shifts the 11.4-day fix by 13.5~km (0.0008 in hemisphere probability), and 0.0012~rad declination ring shifting alters 169-station mean error by $<1.5$~km. Widening $\sigma_{b,f}$ in Eq.~(\ref{eq:varpro}) by 20\% shifts four-wave development mean error by 331~km (dropping $(b_f - b_{0,f})^2$ degrades median error by $>2{,}500$~km), and varying $(\tau_{10}, f_{o\mathrm{F2}})$ from $(1.05, 0.80\,f_{o\mathrm{F2}})$ to $(2.15, 1.20\,f_{o\mathrm{F2}})$ keeps 182-station balanced accuracy at 77.1\% to 77.8\% and MAP median at 6,768 to 7,155~km ($p_{10}$ of 2,068 to 2,136~km).

\paragraph{Code and data availability.} The solver, all anonymized WebSDR, 21-day and four-season e-CALLISTO, L-band 21~cm SDR, multi-site LEO Doppler and HI4PI benchmark archives, and the reproduction script for Tables~\ref{tab:leodoppler} and~\ref{tab:skybeam}--\ref{tab:ablation} are archived at \href{https://github.com/CharlesCNorton/blindfix}{github.com/CharlesCNorton/blindfix}. Raw indoor captures are withheld to protect residential coordinates.

\end{document}